\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\En}{\mathcal E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\W}{\mathcal W}
\newcommand{\one}{\mathbf 1}
\newcommand{\D}{\mathcal D}

\hypersetup{
  pdftitle={A sharp comparison of discrete exclusion with a single walk},
  pdfauthor={Formal Network Science},
  pdfsubject={The spectral comparison conjecture for degree-biased exclusion},
  pdfkeywords={Exclusion process, spectral gap, discrete time, minimum degree}
}

\title[Discrete exclusion and a single walk]{A sharp comparison of discrete exclusion\\ with a single walk}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Diaconis and Saloff-Coste conjectured that the relaxation time of discrete exclusion
with $r$ particles is at most a constant times $r$ times the relaxation time of a
single walk. In their chain a particle is selected with probability proportional to its
site's degree. A clique with one pendant edge refutes the conjecture simultaneously for
every particle count above one and below the graph order.

A single walker leaves the pendant vertex immediately. In exclusion, proposals from the
leaf compete with proposals from every occupied site in the clique. The occupancy
indicator detects this delay.

We prove a comparison using the mean degree. On connected simple graphs of order $n$
and minimum degree at least $s$, the smallest ratio of $r$ times the exclusion gap to
the walk gap is asymptotic to $rs/(s+(r-1)(n-1))$, uniformly for integers $1\le s<n$
and $2\le r<n$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Place $r$ particles at distinct vertices of a connected graph. In one step choose a
directed edge uniformly among those with occupied source. Move the particle if the
destination is empty. Otherwise leave all particles in place. This rule selects each
particle with probability proportional to the degree of its site. A single particle
performs simple random walk.

Does it take at most a constant times $r$ times as long to relax to equilibrium as for
a single walk? Diaconis and Saloff-Coste~\cite[(3.2), (6.6)]{DS} proposed this
comparison in 1993. We use their discrete chain and their algebraic ordering of
eigenvalues. Write $\gamma$ for one minus the second largest eigenvalue of the walk and
$\gamma_r$ for the corresponding gap on $r$-sets. Their conjecture asks whether
\[
               R_r(G)=\frac{r\gamma_r}{\gamma}\ge c
\]
with an absolute $c>0$ for every connected graph and $1\le r<n$, where $n$ is the
number of vertices. We work with finite undirected simple graphs. Failure in this class
suffices to answer the question.

\subsection{The answer}
Attach a leaf to a clique. A walker at the leaf moves at the next step. With another
particle in the clique, the edge from the leaf must compete with all the edges out of
that particle's site.

\begin{mainanswer}
There is no such $c$. For each $c>0$, every sufficiently large clique with one pendant
edge satisfies $R_r(G)<c$ simultaneously for all $2\le r<n$.
\end{mainanswer}

Thus the conjecture fails even for a pair of particles and even for a single vacancy.
In the latter case a move can change the occupancy of the leaf only when the vacancy
reaches one end of its edge. At $r=1$ the ratio equals one.

\subsection{Extensions}
Which degree bounds guarantee the comparison? Write $d_i$ for the vertex degrees, and put
\[
 s=\min_i d_i,\qquad b=\frac1n\sum_i d_i,\qquad
 u^2=\frac{s}{n}\sum_i\frac1{d_i},\qquad
 d_r^*=\max_{|A|=r}\frac1r\sum_{i\in A}d_i,
\]
with $u\ge0$. The bound in terms of $d_r^*$ is immediate from the unit-rate gap
identity. The mean degree can be much smaller.

\begin{extension}[Mean degree]\label{ext:mean}
For every $1\le r<n$,
\[
 R_r(G)\ge \max\left\{\frac{s}{d_r^*},
               \frac{s}{b(1+u/\sqrt r)^2}\right\}.
\]
\end{extension}

Since $u\le1$, bounded $b/s$ suffices, even if the largest degree is unbounded. This
covers all trees. On a regular graph the ratio is exactly one.

What loss is unavoidable knowing only the order, the minimum degree and the particle
count? For integers $1\le s<n$ and $2\le r<n$ let $L(n,s,r)$ be the infimum of $R_r(G)$
over connected simple graphs on $n$ vertices with minimum degree at least $s$.

\begin{extension}[Sharp factor]\label{ext:sharp}
As $n\to\infty$, uniformly over these integers $s$ and $r$,
\[
      L(n,s,r)\sim \frac{rs}{s+(r-1)(n-1)} .
\]
A clique of order $n-1$ with one extra vertex joined to $s$ clique vertices attains this equivalent.
\end{extension}

For a fixed pair of particles and $s=o(n)$ the factor is asymptotic to $2s/n$. With a
growing number of particles it is asymptotic to $s/(n-1)$ for every choice of $s$. The
term $s$ in the denominator matters when $r$ is fixed and the degrees grow in
proportion to $n$.

\subsection{Prior work}
Diaconis and Saloff-Coste~\cite[Theorem~3.1 and p.~727]{DS} give a gap bound using
paths for the underlying walk and the largest occupied average degree. Their conjecture
replaces the path estimate by the actual gap of the walk. They point out that the
product model, moving a uniformly chosen coordinate, gives the factor one. Their later
comparison~\cite[Theorem~4.5]{DS96} includes a logarithmic Sobolev bound. The uniform
choice of a particle on an irregular graph, discussed in~\cite[pp.~727--728,
item~5]{DS}, defines a different exclusion chain.

For fixed symmetric edge rates the exclusion gap equals the walk gap by Caputo, Liggett
and Richthammer~\cite[Section~4.1.1, (4.1)]{CLR}. The uniform law on sets is then
reversible, as in the cutoff problem of Hermon, Kozma and Salez~\cite[(2)]{HKS}. In the
discrete model the number of proposals depends on the set. This changes the reversible
masses to the sums of the occupied degrees. We include a proof of the unit-rate
identity for exclusion, using the network reduction of~\cite{CLR} and Cesi's approach
to the octopus inequality~\cite[Section~4]{Cesi}.

\subsection{Proof strategy}
Test the occupancy of the extra vertex. Changes of this indicator cost only its
incident edges, while its variance reflects the degrees of all the other particles. The
clique keeps the walk gap close to one. Together these facts give the counterexample
and the upper bound in Theorem~\ref{ext:sharp}.

For Theorem~\ref{ext:mean} group the values of a test function by the sites present in
the configuration. The Euclidean norms of these groups form a function on vertices
whose energy is at most the exclusion energy. Comparing its uniform and degree-weighted
means brings the average degree into the estimate.

The direct bound using the maximum occupied degree can charge all $r$ particles at the
largest degree. To obtain the sharp constant we have to save the cost of one such
particle. When $s/n$ is small we separate configurations supported on high-degree
sites. The test varies little there, and the part of it that is additive in the sites
controls its mean there. For large $s$ we fix all but one particle and average across
blocked components. A contraction on functions of subsets then gives the factor $r-1$
in the denominator.

\section{Proof of the main theorem}\label{sec:proof}
We compare the energy needed to change a value at the extra vertex with the stationary
mass of configurations containing it. We keep its degree arbitrary for use in the
sharpness argument.

\subsection{The reversible masses}
For positive masses $w$ put
\[
 \W_w(f,c)=\sum_x w_x(f_x-c)^2,\qquad
 \Var_w f=\min_{c\in\mathbb R}\W_w(f,c).
\]
Call $a$ admissible for a cost $v$ and energy $E$ if for every $f$ there is a real $c$
with $a v(f,c)\le E(f)$. For a finite reversible chain with cost $\W_w$ and the
corresponding Dirichlet form, the largest admissible number is its gap. We give the
variational details in Appendix~\ref{ap:gap}.

The mass of a vertex is $d_i$ and that of an $r$-set $A$ is $D_A=\sum_{i\in A}d_i$.
Indeed each allowed move from $A$ has probability $1/D_A$. The reverse move has the
same stationary flow, equal to one with these masses. Blocked proposals still
contribute to $D_A$. With $A-i+j=(A\setminus\{i\})\cup\{j\}$, the energies are
\begin{align*}
 \En(g)&=\sum_{\{i,j\}\in E(G)}(g_i-g_j)^2,\\
 \En_r(f)&=\frac12\sum_{|A|=r}\sum_{i\in A}\sum_{\substack{j\notin A\\j\sim i}}
                  \bigl(f(A)-f(A-i+j)\bigr)^2 .
\end{align*}
Throughout, sums over configurations use counting measure unless we display a weight.
Edge transpositions on a connected graph generate all permutations, so the chain is
irreducible.

\subsection{A fast walk}
Let $V$ be a clique of order $m\ge2$, and join $o$ to the members of $H\subseteq V$
with $|H|=s\ge1$. The resulting graph $G_{m,s}$ has order $m+1$ and minimum degree $s$.
The walk form on the clique plus the incident edges at $o$ gives a bound independent of
$s$.
\begin{lemma}\label{lem:clique}
For $c$ the uniform mean of $g$ on $V$ and $U=\sum_{i\in V}(g_i-c)^2$,
\[
 \frac12\sum_{i,j\in V}(g_i-g_j)^2=mU .
\]
\end{lemma}
\begin{proof}
Expand about $c$. The mixed term vanishes since $\sum_i(g_i-c)=0$.
\end{proof}

\begin{theorem}\label{thm:walk}
If $1\le t\le\sqrt m$, then $\gamma\ge t/(t+2)$ on $G_{m,s}$.
\end{theorem}
\begin{proof}
With $a=g_o$ and $B=\sum_{i\in H}(a-g_i)^2$, the energy is $mU+B$ by
Lemma~\ref{lem:clique}. For each $i\in H$,
\[
 t(a-c)^2\le(t+1)(a-g_i)^2+(t^2+t)(g_i-c)^2
\]
by the square of $(a-g_i)-t(g_i-c)$. Summation yields
\[
 t\W_d(g,c)\le(t+1)B+[t(m-1)+t^2+2t]U
 \le(t+2)(B+mU),
\]
since $t^2+t\le2m$.
\end{proof}

\subsection{The cost of occupying the extra vertex}
Set $k=r-1$, so $0\le k<m$. Define $I(A)=\one_{\{o\in A\}}$. The layer with $I=0$
consists of $(k+1)$-sets of $V$. That with $I=1$ is indexed by $k$-sets of $V$. Put
$P=\binom m{k+1}$, $Q=\binom m k$ and $C=\binom{m-1}k$.

\begin{lemma}\label{lem:layers}
The layer sizes satisfy $(k+1)P=m C=(m-k)Q$.
\end{lemma}
\begin{proof}
Count a $(k+1)$-set with a marked member by marking first or last, or by adding the mark to a $k$-set.
\end{proof}

\begin{lemma}\label{lem:mass}
For every real $c$, $\W_D(I,c)\ge k(m-1) C$.
\end{lemma}
\begin{proof}
Each occupied clique site contributes at least $m-1$ to the mass. By Lemma~\ref{lem:layers},
\begin{align*}
 \W_D(I,c)&\ge(m-1)\{P(k+1)c^2+Qk(1-c)^2\}\\
 &=(m-1)\left\{kC+\frac Qm(mc-k)^2\right\}.
\end{align*}
\end{proof}

\begin{lemma}\label{lem:cut}
The indicator has energy $\En_r(I)=sC$.
\end{lemma}
\begin{proof}
Only moves involving $o$ contribute. Count them from the occupied side. Choose a
neighbour in $H$ and then $k$ clique sites avoiding that neighbour.
\end{proof}

\begin{theorem}\label{thm:slow}
Every nonnegative admissible constant $b_0$ for the exclusion form satisfies $b_0 k(m-1)\le s$.
\end{theorem}
\begin{proof}
Apply the inequality to $I$ and use Lemmas~\ref{lem:mass} and~\ref{lem:cut}. Cancel $C>0$.
\end{proof}

\begin{theorem}\label{thm:ratio}
Suppose $1\le t\le\sqrt m$ and $c\ge0$. If every admissible single-walk constant $a$
gives an admissible exclusion constant $ca/(k+1)$, then
\[
 c\,t k(m-1)\le s(t+2)(k+1).
\]
\end{theorem}
\begin{proof}
Use $a=t/(t+2)$ from Theorem~\ref{thm:walk} in Theorem~\ref{thm:slow}.
\end{proof}

\begin{theorem}\label{thm:failure}
Let $s=1$. For each $c>0$ and all sufficiently large $m$, the walk admits $1/3$ and the
occupation layers fail to admit $c/(3r)$ for every $2\le r\le m$.
\end{theorem}
\begin{proof}
Take $m>1+6/c$. Theorem~\ref{thm:walk} applies at $t=1$. If $c/(3r)$ were admissible,
Theorem~\ref{thm:slow} with $s=1$ would give $c(m-1)\le3(k+1)/k\le6$.
\end{proof}

\subsection{The graph and the occupation layers}
The same decomposition gives the exact forms that will be useful for the sharp bound.
Take a function $f_0$ on the $(k+1)$-sets of the clique and $f_1$ on its $k$-sets. The
internal energy of each function uses just the clique edges. Write $B+i=B\cup\{i\}$.

\begin{lemma}\label{lem:attachment}
The graph $G_{m,s}$ is connected. Its exclusion inequality at any $a$ is equivalent to
the inequality on pairs $(f_0,f_1)$ with masses
\[
  (k+1)(m-1)+|A\cap H|,\qquad s+k(m-1)+|B\cap H|
\]
on the respective layers. The energy is the sum of the internal energies and
\[
       \sum_{i\in H}\sum_{\substack{B\subseteq V\setminus\{i\}\\ |B|=k}}
                  \bigl(f_1(B)-f_0(B+i)\bigr)^2 .
\]
The walk inequality is the corresponding one on the clique with the additional value at
$o$, masses $m-1+\one_{\{i\in H\}}$ and $s$, and one edge square for each $i\in H$ in
addition to the clique energy.
\end{lemma}
\begin{proof}
The nonempty set $H$ connects $o$ to the clique. Split a configuration according to
whether it contains $o$, deleting $o$ when present. This gives precisely the two layers
and the indicated degree sums. The only moves between the layers exchange $o$ with an
unoccupied $i\in H$. The vertex case follows by separating the edges incident to $o$.
\end{proof}

\begin{corollary}\label{cor:graph-failure}
For each $c>0$ and all sufficiently large $m$, on $G_{m,1}$ the walk admits $1/3$ and
exclusion fails to admit $c/(3r)$ simultaneously over $2\le r\le m$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:failure} under the identification of Lemma~\ref{lem:attachment}.
\end{proof}

In particular $\gamma\ge1/3$ and $\gamma_r<c/(3r)$ throughout this range, giving the
main theorem. Only the walk estimate and the occupation test enter this argument.

\section{Proof of Theorem A. A bound using the mean degree}
The comparison with counting measure takes care of the largest occupied average
$d_r^*$. To use $b$ instead we need to control the concentration of a test function on
sets of large total degree.

\subsection{Transfer of admissible constants}
With counting masses and the same energies, the admissible constants on vertices and
configurations agree. This is the unit-rate identity of~\cite[(4.1)]{CLR}, proved in
the form we need in Theorem~\ref{thm:unit} below.

\begin{theorem}\label{thm:transfer}
Suppose $v,u_0$ are mass costs for $e$ and $w,z$ are mass costs for $E$. Suppose $s
u_0\le v$ and $w\le D z$ pointwise, with $s\ge0$ and $D>0$. If every admissible
constant for $(u_0,e)$ is admissible for $(z,E)$, then $a\ge0$ admissible for $(v,e)$
gives $sa/D$ admissible for $(w,E)$.
\end{theorem}
\begin{proof}
Use the centre for $v$ to obtain $sa$ for $u_0$. Transfer $sa$ to $z$ and use the
centre for $z$ in $w$.
\end{proof}

\subsection{Two ways of centring}
We first record the inequalities behind the comparison. The uniform centre is
convenient for counting particles. The degree-weighted centre is the one that minimizes
the cost of a walk test.

\begin{lemma}\label{lem:fiber}
If $f,g$ have Euclidean lengths $a,b$, then $(a-b)^2\le\sum_i(f_i-g_i)^2$.
\end{lemma}
\begin{proof}
Cauchy--Schwarz gives $\sum_i f_i g_i\le ab$. Expand.
\end{proof}

\begin{lemma}\label{lem:center}
Let $d_i>0$ have mean $b$ over $n$ sites. Write $a$ for the uniform mean of $g$ and $c$
for its $d$-weighted mean. Then
\[
 n\sum_i d_i(g_i-a)^2\le b\left(\sum_i d_i^{-1}\right)\sum_i d_i(g_i-c)^2 .
\]
\end{lemma}
\begin{proof}
Set $Z=\sum_i d_i(g_i-c)^2$. By weighted centring and Cauchy--Schwarz,
\[
 b^2 n^2(a-c)^2
 =\left(\sum_i (b-d_i)(g_i-c)\right)^2
 \le\left(b^2\sum_i d_i^{-1}-nb\right)Z.
\]
Use $\sum_i d_i(g_i-a)^2=Z+nb(a-c)^2$.
\end{proof}

\begin{theorem}\label{thm:moment}
With the same means, take positive $s,t,u,\gamma$ with $nu^2=s\sum_i d_i^{-1}$. If
\[
 s\gamma\sum_i g_i^2\le t^2 E,\qquad \gamma\sum_i d_i(g_i-c)^2\le E,
\]
then
\[
 s\gamma\sum_i d_i g_i^2\le b(t+u)^2 E.
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:center}, $s\gamma\sum_i d_i(g_i-a)^2\le b u^2 E$.
Also $na^2\le\sum_i g_i^2$, so $s\gamma nba^2\le bt^2 E$. Expand the square of $t(g_i-a)-ua$ to obtain
\[
 tu\,g_i^2\le (t+u)\{t(g_i-a)^2+ua^2\}.
\]
Multiply by $s\gamma d_i$, sum and cancel $tu$.
\end{proof}

\subsection{A function on sites}
Write $\|f\|^2=\sum_A f(A)^2$, with the analogous convention on vertices.

\begin{lemma}\label{lem:occupation}
For any real function $f$ on the $r$-sets define $g_i=(\sum_{A\ni i} f(A)^2)^{1/2}$. Then
\[
       \En(g)\le\En_r(f),\qquad
       \|g\|^2=r\|f\|^2,\qquad
       \sum_i d_i g_i^2=\sum_A D_A f(A)^2.
\]
\end{lemma}
\begin{proof}
Pair the sets containing $i$ with those containing $j$ by the transposition $(ij)$.
Common sets are fixed. For each edge $\{i,j\}$, Lemma~\ref{lem:fiber} gives
\[
 (g_i-g_j)^2\le\sum_{A\ni i,\ j\notin A}\bigl(f(A)-f(A-i+j)\bigr)^2.
\]
Summing over edges counts every unordered move once. Interchanging sums gives the two identities.
\end{proof}

The bound in Theorem~\ref{thm:moment} can be sharpened by retaining the variance term
when estimating the mean. We include this refinement because it is exact on regular
graphs.

\begin{lemma}\label{lem:refined-moment}
Use the means $a,b,c$ of Lemma~\ref{lem:center} and positive $s,\gamma$, with $0<d_i\le
M$ and $s\le M$. Suppose $r\ge2$, $nu^2=s\sum_i d_i^{-1}$ and
\[
 s\gamma\sum_i g_i^2\le r E,\qquad \gamma\Var_d g\le E .
\]
Then
\[
 s\gamma\sum_i d_i g_i^2\le
 \left[s+b\left(\sqrt{r-s/M}+\sqrt{u^2-s/b}\right)^2\right]E.
\]
\end{lemma}
\begin{proof}
Write $q=s/M$, $h=\gamma\Var_d g$, $x=ns\gamma$ and $w=\sqrt{u^2-s/b}$. Cauchy--Schwarz
gives $u^2\ge s/b$. By Lemma~\ref{lem:center} and $\W_d(g,a)=\Var_d g+nb(a-c)^2$ we
have $x(a-c)^2\le w^2h$. Also $\Var_d g\le M\sum_i(g_i-a)^2$, hence $xa^2\le rE-qh$.
The product $(rE-qh)h$ is at most $(r-q)E^2$ since their difference in reverse order is
$(E-h)(rE-q(E+h))\ge0$. Thus
\[
 xc^2\le rE-qh+2w\sqrt{r-q}\,E+w^2h .
\]
The left side of the claimed bound is $sh+bxc^2$. Its upper estimate has coefficient
$s-bq+bw^2\ge0$ on $h$, so we may put $h=E$ there.
\end{proof}

\subsection{The comparison}
In the remaining graph estimates $s$ may be any positive lower bound on the degrees.
Each $\gamma>0$ admissible for the walk can be used in place of its gap.

\begin{theorem}\label{thm:mean}
If $D_A\le rD$ for all configurations then exclusion admits
\[
       \max\left\{\frac{s\gamma}{rD},\frac{s\gamma}{b(\sqrt r+u)^2}\right\}.
\]
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:transfer} with the two counting costs, the weighted costs and
upper bound $rD$. Theorem~\ref{thm:unit} supplies the transfer hypothesis. This proves
the first bound.

Subtract the uniform mean from $f$. The walk inequality gives the counting constant
$s\gamma$, so the same transfer under counting measure yields $s\gamma\|f\|^2\le
E=\En_r(f)$. For $g$ of Lemma~\ref{lem:occupation} we have $s\gamma\|g\|^2\le r E$ and
$\gamma\Var_d g\le E$. Apply Theorem~\ref{thm:moment} at $t=\sqrt r$. The norm
identities give $s\gamma\W_D(f,0)\le b(\sqrt r+u)^2 E$. The centring of $f$ changes
neither its energy nor its minimum cost.
\end{proof}

Taking $D=d_r^*$ proves Theorem~\ref{ext:mean}. For later use the first bound with
$D=n$ gives $\gamma_r\ge s\gamma/(rn)$.

\begin{theorem}\label{thm:refined}
For $2\le r<n$ and $d_i\le M$ put
\[
       P=s+b\left(\sqrt{r-s/M}+\sqrt{u^2-s/b}\right)^2 .
\]
Then exclusion admits $s\gamma/P$.
\end{theorem}
\begin{proof}
For uniformly centred $f$, Theorem~\ref{thm:unit} gives $s\gamma\|f\|^2\le\En_r(f)$.
Lemma~\ref{lem:occupation} gives both hypotheses of Lemma~\ref{lem:refined-moment}. Its
conclusion bounds $s\gamma\W_D(f,0)$ by $P\En_r(f)$, as required.
\end{proof}

\begin{corollary}\label{cor:regular}
For common degree $d$ we have $\gamma_r=\gamma/r$ for every $1\le r<n$, and $P=rd$ at $s=M=d$.
\end{corollary}
\begin{proof}
The masses are $d$ and $rd$, so Theorem~\ref{thm:unit} gives the equivalence of
admissibility at $a$ and $a/r$. Substitute $b=d$ and $u=1$.
\end{proof}

\section{Proof of Theorem B. Configurations on high-degree sites}\label{sec:sparse}
We seek the cost of $r-1$ particles of degree $n-1$ and one of degree $s$. First
suppose that $s$ is small compared with $n$. Charging $n$ for every particle loses the
factor $r/(r-1)$, which matters even as $n$ grows when $r$ stays fixed.

The difficulty lies in configurations on which \emph{all} particles have high degree.
The walk inequality can control the variation of a test among such configurations once
it is extended across occupied sites. A separate estimate is needed for its average
there. We use the additive projection to keep track of this average.

\subsection{Extending across occupied sites}
Fix $k=r-1$. For each $k$-set $B$ we want a function $g_B$ on vertices such that
$g_B(x)=f(B+x)$ for $x\notin B$. The challenge is to choose its values on $B$. Define
\[
 C_r=1+6k(2r+kr^2).
\]

\begin{lemma}\label{lem:blocked}
For every test on $r$-sets one can choose these extensions so that
\[
                     \sum_B\En(g_B)\le C_r\En_r(f).
\]
\end{lemma}
\begin{proof}
On each connected component of $G[B]$ choose an outside neighbour $y$ and give the
entire component the value $f(B+y)$. Give it zero if no such neighbour exists. Edges
inside $B$ cost nothing. Edges outside $B$ give exactly $\En_r(f)$ after summing over
$B$, since the intersection of the endpoints of a move recovers $B$.

To charge the remaining edges to legal moves, write
\[
 I_y(A)=\sum_{\substack{w\in A\\w\sim y}}
               (f(A)-f(A-w+y))^2,\qquad L_A=\sum_{y\notin A} I_y(A).
\]
Here $y\notin A$ and $\sum_A L_A=2\En_r(f)$. Consider an edge $ux$ with $u\in B$,
$x\notin B$. Let $v$ be a vertex in the component of $u$ adjacent to its chosen $y$. If
$x=y$ the cost vanishes. Otherwise put $A=B+x$ and $F(z)=f(A-z+y)$ for $z\in A$.
Compare in order
\[
             f(B+x),\qquad F(v),\qquad F(u),\qquad f(B+y).
\]
The first and last squared differences are bounded by $I_y(B+x)$ and $I_x(B+y)$. To get
from $v$ to $u$, move the vacancy along a simple path in $G[B]$. When the vacancy is at
$z$, the next squared difference is charged to $I_z(A-z+y)$. Cauchy--Schwarz along the
path and then across the three differences gives
\begin{align}
 (f(B+x)-f(B+y))^2&\le 3J(B,x,y),\label{eq:charge}\\
 J(B,x,y)&=I_y(B+x)+I_x(B+y)+k\sum_{z\in A}I_z(A-z+y).\notag
\end{align}
Sum over $B$ and ordered distinct $x,y\notin B$. Each of the first two terms totals
$r\sum_A L_A$, by marking one member in an $r$-set. In the last sum, first mark $x$ in
$A$. Replacing $A$ by $A'=A-z+y$ leaves a mark $y\in A'$ and a vacancy $z$ outside
$A'$. Thus
\begin{equation}\label{eq:charges}
      \sum_{B,x,y}J(B,x,y)=(2r+kr^2)\,2\En_r(f).
\end{equation}
For each $B,x$ we may have to pay for $k$ different $u$. Multiplying by $3k$ and adding
the outside energy proves the bound.
\end{proof}

\subsection{Projection onto additive functions}
Write $N=\binom nr$, $D=\binom{n-1}{r-1}$ and $\kappa=(n-r)/(n-1)$. The letter $D$
without a subscript denotes the size of an occupation fibre. For a test with $\sum_A
f(A)=0$, set
\[
 c_i=D^{-1}\sum_{A\ni i}f(A),\qquad
 F(A)=\kappa^{-1}\sum_{i\in A} c_i,\qquad R=f-F.
\]
Here and below $1\le r<n$, and $r\ge2$ where specified.

\begin{lemma}\label{lem:projection}
The vector $c$ has sum zero. The residual $R$ has zero total and zero sum on every
occupation fibre. Moreover,
\begin{align*}
 \|f\|^2&=\|F\|^2+\|R\|^2,&
 \|F\|^2&=(D/\kappa)\|c\|^2,\\
 \En_r(f)&=\En_r(F)+\En_r(R),&
 \En_r(F)&=(D/\kappa)\En(c).
\end{align*}
\end{lemma}
\begin{proof}
Each set is counted $r$ times, so $\sum_i c_i=0$ and $\sum F=\sum R=0$. By
Lemma~\ref{lem:layers}, $nD=rN$ and $\binom{n-2}{r-1}=\kappa D$. The difference of the
fibre sums of $F$ at distinct $i,j$ equals the sum of the moving differences
$F(A)-F(A-i+j)$ over $A$ containing $i$ and missing $j$. Each difference is
$(c_i-c_j)/\kappa$, giving $D(c_i-c_j)$ in total. Hence the fibre sums of $R$ are
constant and their total vanishes.

Expanding $F$ in $\sum_A F(A)R(A)$ and $\sum_A F(A)^2$ gives the first line. On each
edge the moving differences of $F$ are constant and those of $R$ sum to zero. The
energy therefore splits, and each edge contributes $\kappa D$ copies of the squared
moving difference to $\En_r(F)$. These calculations work with arbitrary symmetric edge
weights.
\end{proof}

Let $H$ be a set of $m$ sites, let $h=m/n$ and put $X(A)=|A\cap H|$. Take $a$ with
$ma=\sum_{i\in H}c_i$. Use the notation
\[
       S=\|f\|^2,\qquad E=\En_r(f),\qquad T=\frac{E}{s\gamma}.
\]

\begin{lemma}\label{lem:projection-bound}
Suppose the degrees are at least $s>0$ everywhere and at least $e\ge s$ on $H$. For a
uniformly centred $f$,
\[
   S+\frac{rN}{\kappa}\theta a^2\le T,\qquad
   \theta=\frac{m(e-s)}{ns+m(e-s)}.
\]
\end{lemma}
\begin{proof}
For any $z$, the zero sum of $c$ and the definition of $a$ give
\[
 \sum_i d_i(c_i-z)^2
 \ge s\|c\|^2+ns z^2+m(e-s)(a-z)^2
 \ge s\|c\|^2+ns\theta a^2 .
\]
Apply the walk inequality to $c$. Theorem~\ref{thm:unit} gives the counting constant
$s\gamma$ on the residual. Use Lemma~\ref{lem:projection} to add the energies and
$nD=rN$ from Lemma~\ref{lem:layers}.
\end{proof}

\subsection{Saving the last particle}
Only the configurations with $X=r$ have $X>r-1$. We estimate their contribution using a
centre $z$ chosen just for them. Put $\Delta_z=\sum_{A\subseteq H,\,|A|=r}(f(A)-z)^2$.

\begin{lemma}\label{lem:scalar}
For $r\ge2$, every uniformly centred test and every $z$ satisfy
\[
       h\sum_A X(A) f(A)^2\le (r-1)S+rh^2Na^2+h\Delta_z.
\]
\end{lemma}
\begin{proof}
On $X=r$ write $P$ for the number of sets, $Q$ for the sum of $f$ and $Z$ for the sum
of $f^2$. Minimizing over $z$ gives $PZ\le Q^2+P\Delta_z$. Pairing $f$ with the centred
indicator of $X=r$ gives $Q^2\le P(N-P)S/N$ by Cauchy--Schwarz. Hence
$NZ\le(N-P)S+N\Delta_z$, including $P=0$.

Let $\ell(A)=(r-1-X(A))_+=r-1-X(A)+\one_{\{X(A)=r\}}$ and $U=\sum_A\ell(A)f(A)^2$.
Lemma~\ref{lem:layers} gives $\sum X=rhN$ and $\sum Xf=rhNa$ by summing over the sites
of $H$. Thus
\[
     Q=rhNa+\sum_A\ell(A)f(A),\qquad
     rhN+\sum_A\ell(A)=P+(r-1)N=:B .
\]
Weighted Cauchy--Schwarz gives $Q^2\le B(U+rhNa^2)$. Adding $PZ\le Q^2+P\Delta_z$ to
$r-1$ times the bound on $NZ$ yields
\[
 Z-U\le\frac{(r-1)(N-P)}{B}S+rhNa^2+\Delta_z .
\]
Since $B\ge rhN$, we have $h(N-P)\le(1-h)B$. Substitute into $\sum Xf^2=(r-1)S+Z-U$.
\end{proof}

\begin{lemma}\label{lem:concentration}
If $1\le r<m$ and $d_i\ge e>0$ on $H$, there is a $z$ such that
\[
                  e\gamma\Delta_z\le C_r E.
\]
\end{lemma}
\begin{proof}
For each $(r-1)$-set $B\subseteq H$ choose a walk centre $c_B$ for the extension in
Lemma~\ref{lem:blocked}. Keeping only the costs on $H\setminus B$ gives
\[
 e\gamma\sum_{B\subseteq H,\,|B|=r-1}
                  \sum_{i\in H\setminus B}(f(B+i)-c_B)^2\le C_r E.
\]
On the complete graph on $H$ the exclusion energy of the restriction of $f$ is the sum
over the same $B$ of the clique energies on $H\setminus B$. By Lemma~\ref{lem:clique}
each such energy is at most $m$ times the corresponding inner sum. The counting gap on
the full clique is $m$ by the same identity. Apply Theorem~\ref{thm:unit} and cancel
$m$.
\end{proof}

\begin{lemma}\label{lem:high}
Suppose $m>0$, $e>0$, $d_i\ge e$ on $H$ and $d_i\le e$ off $H$. Then
\[
 \frac1n\W_D(f,0)\le h\sum_A X(A)f(A)^2+
        \frac{5re}{m}S+\left(2+\frac{4e}{m}\right)\frac E{e\gamma}.
\]
\end{lemma}
\begin{proof}
For the site norms $g$ of Lemma~\ref{lem:occupation}, choose $c$ by the walk inequality. Then
\[
 \sum_{i\in H}(g_i-c)^2\le\frac{E}{e\gamma},\qquad
 mc^2\le 2rS+\frac{2E}{e\gamma}.
\]
For $i\in H$ let $q_i$ count its neighbours outside $H$. We have $d_i\le m+q_i$,
$q_i\le n$, and $\sum_{i\in H}q_i\le ne$ by counting from outside. Separate $\sum_i
d_ig_i^2$ into the part off $H$, the contribution at most $m\sum_{i\in H}g_i^2$ on $H$
and the remainder. For the last part use
\[
 \sum_{i\in H}q_i g_i^2
 \le 2n\sum_{i\in H}(g_i-c)^2+2ne c^2 .
\]
The part off $H$ is at most $erS$, and $\sum_{i\in H}g_i^2=\sum_A X(A)f(A)^2$. Divide
by $n$ and use $m\le n$.
\end{proof}

\subsection{Choosing a degree threshold}
We can balance the number of sites in $H$ against the variation of $f$ there by
choosing a threshold $e$. The next estimate allows ties at $e$ on either side.

\begin{theorem}\label{thm:finite}
Let $d_i\ge s>0$ everywhere, $d_i\ge e>s$ on $H$ and $d_i\le e$ off $H$. If $2\le r<m$,
exclusion admits $s\gamma/(nA)$, where
\[
 A=\max\{r-1,1/\theta\}+\frac{5re}m+
                 \left(2+\frac{4e}m+C_r\right)\frac{s}{e}.
\]
\end{theorem}
\begin{proof}
Subtract the uniform mean. Lemma~\ref{lem:projection-bound} gives $S+rh^2N\theta a^2\le
T$ since $h,\kappa\le1$. Choose $z$ by Lemma~\ref{lem:concentration}.
Lemma~\ref{lem:scalar} then bounds $h\sum_A X(A)f(A)^2$ by
\[
             \max\{r-1,1/\theta\}T+C_r(s/e)T .
\]
Insert this and $S\le T$ into Lemma~\ref{lem:high}. The resulting upper bound $nAT$ on
$\W_D(f,0)$ applies in particular to the minimum cost.
\end{proof}

\begin{corollary}\label{cor:quantitative}
If $2\le r<n/16$ and $0<s\le n/256$, exclusion admits
\[
 \frac{s\gamma}{n\{r-1+(24+80r+C_r)\sqrt{s/n}\}}.
\]
\end{corollary}
\begin{proof}
Take $0<\rho\le1/16$ with $s\le n\rho^2$ and put $H=\{i:d_i\ge e\}$ for $e=n\rho$. If
$m\le n/16$ then $b\le m+e\le n/8$. Hence $b(\sqrt r+u)^2\le nr/2\le n(r-1)$ and
Theorem~\ref{thm:mean} suffices.

Otherwise $m>r$, $e/m\le16\rho\le1$ and
\[
 \frac1\theta=1+\frac{ns}{m(e-s)}
             \le1+\frac{16\rho}{1-\rho}\le1+18\rho .
\]
Thus Theorem~\ref{thm:finite} gives the bound with
\begin{equation}\label{eq:tuned}
       A\le r-1+(18+80r)\rho+(6+C_r)\frac{s}{n\rho}.
\end{equation}
Set $\rho=\sqrt{s/n}$.
\end{proof}

\begin{corollary}\label{cor:uniform}
For $0<\rho\le1/16$, $1\le s\le n\rho^5$ and $2\le r<n$, exclusion admits
\[
               \frac{s\gamma}{n(r-1)(1+200\rho)}.
\]
\end{corollary}
\begin{proof}
When $r\rho>1$, Theorem~\ref{thm:mean} with $D=n$ suffices since
$r\le(r-1)(1+200\rho)$. Otherwise $r\le n\rho^4<n/16$. Use Theorems~\ref{thm:mean}
and~\ref{thm:finite} at $e=n\rho$ as in the derivation of~\eqref{eq:tuned}. The error
terms there satisfy
\[
 18+80r\le178(r-1),\qquad
 6+C_r\le22(r-1)r^3,\qquad
 r^3s/(n\rho)\le\rho(r\rho)^3\le\rho .
\]
\end{proof}

For fixed $r$, Corollary~\ref{cor:quantitative} loses only $O_r(\sqrt{s/n})$ in the
relative lower bound. Choosing $\rho=(s/n)^{1/5}$ in Corollary~\ref{cor:uniform} gives
a rate valid for all particle counts when $s/n$ is small enough.

\begin{theorem}\label{thm:sharp}
If $n\to\infty$ and $s=o(n)$ for integers $1\le s<n$ and $2\le r<n$, then
\[
             L(n,s,r)\sim \frac{r}{r-1}\frac{s}{n-1}.
\]
\end{theorem}
\begin{proof}
Write $m=n-1$. On $G_{m,s}$ use Lemma~\ref{lem:attachment}, Theorem~\ref{thm:walk} with
$t=\sqrt m$ and Theorem~\ref{thm:slow} with $k=r-1$. Together with
Corollary~\ref{cor:uniform} these yield, for any fixed $0<\rho\le1/16$ and all
sufficiently large $n$,
\[
 \frac{1-1/n}{1+200\rho}
 \le\frac{L(n,s,r)}{rs/((r-1)m)}
 \le\frac{m}{m-1}\left(1+\frac2{\sqrt m}\right).
\]
Let $n$ grow and then let $\rho$ decrease to zero.
\end{proof}

\section{Proof of Theorem B. Large degrees and conclusion}\label{sec:dense}
When $s$ is of order $n$, discarding the cost of the last particle would change the
answer. Instead, subtract a multiple of the degree cost from the walk energy. The
resulting form can be negative in one direction. We choose a centre for the exclusion
test that limits the effect of this direction when we sum over the particles.

\subsection{The shifted walk form}
Here $a,b$ denote bounds for a quadratic form, and $u$ is a vector. Put $M=n-1$.

\begin{lemma}\label{lem:onebody}
For $0\le\tau\le1$ set
\[
        t=\tau\gamma,\qquad a=(1-\tau)s\gamma,\qquad b=tM .
\]
There is a Euclidean unit vector $u$ on vertices such that
\begin{equation}\label{eq:shift}
 \En(g)-t\W_d(g,0)\ge a\|g\|^2-(a+b)\langle u,g\rangle^2
\end{equation}
for every $g$.
\end{lemma}
\begin{proof}
On $\sum_i d_i g_i=0$ the walk inequality bounds the left side below by
$(\gamma-t)\W_d(g,0)\ge a\|g\|^2$. On the whole space the lower bound $-b\|g\|^2$
follows from $d_i\le M$. A symmetric form with two eigenvalues strictly below $a$ would
have a two-dimensional subspace on which the bound $a$ fails at every nonzero vector.
This subspace would meet the indicated hyperplane in a nonzero vector. Take $u$ to be a
unit eigenvector for the least eigenvalue.
\end{proof}

\subsection{Contraction on subsets}
For an arbitrary unit vector $u$ let $P_r(A)=\prod_{i\in A}u_i$. For $|B|=r-1$ define
\[
          (T_r f)(B)=\sum_{i\notin B} u_i f(B+i).
\]
The following inequality accounts for the saving of one particle. Without the
orthogonality condition Cauchy--Schwarz gives $r$ in place of $r-1$.

\begin{lemma}\label{lem:tensor}
If $r\ge1$ and $f\perp P_r$ under counting measure, then
\[
                      \|T_rf\|^2\le(r-1)\|f\|^2 .
\]
\end{lemma}
\begin{proof}
The adjoint is $(T_r^*h)(A)=\sum_{i\in A}u_i h(A-i)$, so $T_r^*P_{r-1}=rP_r$. Thus
$h=T_r f$ is orthogonal to $P_{r-1}$. For $r=1$ this gives $h=0$.

For $r\ge2$, the terms exchanging distinct sites agree in $T_rT_r^*$ and
$T_{r-1}^*T_{r-1}$. The difference on the diagonal at $B$ is $1-2\sum_{i\in B}u_i^2$.
By induction,
\[
         \|T_r^*h\|^2\le\|h\|^2+\|T_{r-1}h\|^2\le(r-1)\|h\|^2.
\]
Apply Cauchy--Schwarz to $\|h\|^2=\langle T_r^*h,f\rangle$.
\end{proof}

\begin{lemma}\label{lem:slices}
Suppose~\eqref{eq:shift} holds with $a,b,t\ge0$ and a unit vector $u$. Let $f\perp P_r$
and suppose $g_B(i)=f(B+i)$ for $i\notin B$, with
\[
                  \sum_B\sum_{i\in B}g_B(i)^2\le K\|f\|^2 .
\]
Here $B$ runs over all $(r-1)$-sets. Then for $\delta>0$,
\begin{align*}
 \sum_B\En(g_B)&\ge t\W_D(f,0)+
                   [a-(r-1)b-(a+b)\eta]\|f\|^2,\\
 \eta&=\delta(r-1)+(1+1/\delta)K.
\end{align*}
\end{lemma}
\begin{proof}
Split $\langle u,g_B\rangle$ into its sums outside and inside $B$.
Lemma~\ref{lem:tensor} and Cauchy--Schwarz give
\[
 \sum_B\langle u,g_B\rangle^2
 \le (1+\delta)\|T_rf\|^2+(1+1/\delta)K\|f\|^2
 \le (r-1+\eta)\|f\|^2.
\]
In $\sum_B\|g_B\|^2$ the terms outside $B$ sum to $r\|f\|^2$. With weights $d_i$ they
sum to $\W_D(f,0)$. Drop the remaining nonnegative terms in these sums when
adding~\eqref{eq:shift} over $B$.
\end{proof}

\subsection{Averaging over the boundary}
The extensions used for small $s$ control the energy but may give large values on
occupied sites. When there are many outside neighbours we can average over them.

\begin{lemma}\label{lem:average}
For $s\ge2r$ and $r\ge2$ one can choose extensions satisfying
\begin{align*}
 \sum_B\sum_{i\in B}g_B(i)^2&\le\frac{2(r-1)r}{s}\|f\|^2,\\
 \sum_B\En(g_B)&\le\left(1+\frac{2(C_r-1)}s\right)\En_r(f).
\end{align*}
\end{lemma}
\begin{proof}
Assign each component of $G[B]$ the average of $f(B+y)$ over all distinct $y$ outside
$B$ adjacent to the component. Even a single vertex there has at least $s-(r-2)\ge s/2$
neighbours outside. By Jensen's inequality the square of the average is at most
$(2/s)\sum_{y\notin B}f(B+y)^2$. Count the $r-1$ occupied sites in $B$ and the $r$
possible marks $y$ in $B+y$.

For a boundary edge $ux$ with $u\in B$ apply Jensen's inequality to the squared
difference with this same average. By~\eqref{eq:charge} the cost is at most
$(6/s)\sum_{y\notin B,\,y\ne x}J(B,x,y)$. Sum over at most $r-1$ choices of $u$ and
use~\eqref{eq:charges}. The edges off $B$ still give exactly $\En_r(f)$ and those
inside $B$ cost zero.
\end{proof}

\begin{theorem}\label{thm:dense}
If $2\le r<n$, $0<\rho\le1/16$ and $s\rho^2\ge64r^4$, exclusion admits
\[
          \frac{1-4\rho}{1+\rho}\,\frac{s\gamma}{s+(r-1)M}.
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:onebody} with
\[
 \tau=\frac{(1-4\rho)s}{s+(r-1)M}.
\]
Then $a-(r-1)b=4\rho s\gamma$ and $a+b\le2s\gamma$. Take the extensions of
Lemma~\ref{lem:average}, so $K=2(r-1)r/s$. For $\delta=\rho/r$,
\[
 \delta(r-1)+(1+1/\delta)K\le\rho+\frac{4r^3}{s\rho}\le2\rho,
 \qquad
 \frac{2(C_r-1)}s\le\frac{24r^4}{s}\le\rho .
\]
The coefficient of $\|f\|^2$ in Lemma~\ref{lem:slices} is nonnegative. Thus every
$f\perp P_r$ satisfies
\[
                    t\W_D(f,0)\le(1+\rho)\En_r(f).
\]
If $\sum_A P_r(A)=0$, taking $f=1$ would contradict this inequality. We can therefore
subtract a constant from any test to make it orthogonal to $P_r$. Its energy remains
unchanged.
\end{proof}

\subsection{The matching upper bound}
Return to $G_{m,s}$, $m=n-1$. The cost of the occupied extra vertex contributes to the
term $s$ in the denominator.

\begin{lemma}\label{lem:weighted-cut}
For $k=r-1<m$ every nonnegative admissible exclusion constant $b_0$ on the occupation layers satisfies
\[
                  b_0(s+k(m-1))(m-1)\le sm.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:layers} the test $I$ has cost at centre $c$ at least $A c^2+B(1-c)^2$ with
\[
     A=m(m-1)C,\qquad B=Q(s+k(m-1)).
\]
Here $A+B=Q(m(m-1)+s)\le Qm^2$, so the minimum is at least
\[
 \frac{AB}{A+B}\ge\frac{C(m-1)(s+k(m-1))}{m}.
\]
Use Lemma~\ref{lem:cut} and cancel $C$.
\end{proof}

\begin{theorem}\label{thm:all-bounds}
For integers $1\le s<n$ and $2\le r<n$, if $0<\rho\le1/16$ and $n\rho^{11}\ge64$, then
\[
 \frac{(1-4\rho)(1-1/n)}{1+200\rho}
 \le \frac{L(n,s,r)}{rs/(s+(r-1)(n-1))}
 \le\left(1+\frac1{n-2}\right)^2\left(1+\frac2{\sqrt{n-1}}\right).
\]
\end{theorem}
\begin{proof}
If $s\le n\rho^5$ use Corollary~\ref{cor:uniform}. Its bound gives at least
$(1-1/n)/(1+200\rho)$ for the middle ratio. The same bound holds for $r\rho\ge1$ by
Theorem~\ref{thm:mean} at $D=n$, since $r/(r-1)\le1+200\rho$ in that case. In the
remaining range
\[
            s\rho^2>n\rho^7\ge64/\rho^4\ge64r^4 ,
\]
so Theorem~\ref{thm:dense} gives the lower bound.

For the upper bound apply Lemma~\ref{lem:attachment} on $G_{m,s}$ with $m=n-1$. Use
Theorem~\ref{thm:walk} at $t=\sqrt m$ and Lemma~\ref{lem:weighted-cut}. The ratio in
the middle is at most
\[
       \frac{m}{m-1}\frac{s+(r-1)m}{s+(r-1)(m-1)}
                         \left(1+\frac2{\sqrt m}\right).
\]
The second factor is at most $m/(m-1)$.
\end{proof}

\begin{theorem}\label{thm:all}
Along every sequence of integers with $1\le s<n$, $2\le r<n$ and $n\to\infty$,
\[
                 \frac{L(n,s,r)}{rs/(s+(r-1)(n-1))}\longrightarrow1 .
\]
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:all-bounds} with $\rho=(64/n)^{1/11}$ for all sufficiently large
$n$. Both bounds tend to one.
\end{proof}

The bounds do not depend on $s$ or $r$, and the upper estimate uses just the stated
attachment graph. This proves Theorem~\ref{ext:sharp}.

\section{Discussion}

\subsection{Mathematical implications and limitations}
The sharp factor answers a worst-case question. A degree floor proportional to the
graph order guarantees a constant comparison, and a smaller floor alone cannot do so.
In an individual graph the mean degree may explain more. For a tree we have $s=1$,
$b<2$ and $u\le1$. Thus Theorem~\ref{ext:mean} gives $R_r(G)>1/8$ throughout the range,
even on a star.

Both phenomena depend on the clock. Multiplying the rate out of each configuration by
$D_A$ restores rate one on each legal edge. The counting identity then applies. The
discrete chain in~\cite[(6.6)]{DS} charges time for every proposal, even a blocked one.
Our results concern the algebraic gap. On a bipartite graph the single walk is
periodic, so a positive gap in this sense need not imply convergence in total
variation.

\subsection{Open questions and promising directions}
Is the following finite estimate true with $M=\max_i d_i$?
\[
                      R_r(G)\ \ge\ \frac{rs}{s+(r-1)M}.
\]
The shifted walk estimate~\eqref{eq:shift} works with this $M$. The loss in passing to
exclusion comes from filling the occupied sites of the one-particle tests. The
contraction proof drops the diagonal term $2\sum_{i\in B}u_i^2$. Can this term pay the
cost of filling those sites?

The choice of a particle uniformly, followed by the choice of a neighbour uniformly,
has reversible masses proportional to $\prod_{i\in A}d_i$. Indeed the mass divided by
the degree of the moving particle is the same on both sides of a move. Which degree
parameters give a sharp comparison in this model?

\subsection{AI usage}
AI systems searched the literature, developed the proofs, wrote the manuscript and Lean
code, and performed independent reviews and finite checks. No human verification or
understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 development~\cite{lean} defines the proposal operators, proves reversibility
and identifies the optimal constants with the gaps on the orthogonal complements of
constants. It proves the counterexample, the comparison in terms of degree averages and
the uniform equivalent for all sequences of orders, degree floors and particle counts
in Theorem~\ref{thm:all}. The formal definition of the optimal factor takes the
supremum of constants that transfer every positive admissible walk bound.
Corollary~\ref{cor:spectral-factor} identifies this with the infimum of the gap ratios.

The counting identity for weighted exclusion, including the star inequality, is proved
for arbitrary finite site types. The code works with sums over unordered particle sets
and directed proposals. The extension by boundary averages and the contraction estimate
use the same normalizations as the proof above. The questions about a finite bound and
a uniformly selected particle are outside the formal results.

\appendix
\section{The counting identity for exclusion}\label{ap:unit}
The proof follows the reduction of Caputo, Liggett and Richthammer~\cite[Theorem~2.3
and Sections 2 and 4]{CLR}. We give a calculation of the star inequality for occupation
variables. The square of a signed sum of transposition differences is useful here, as
in Cesi~\cite[Section~4]{Cesi}. Binary occupation lets us evaluate the overlapping
terms directly.

Let $w_{ij}=w_{ji}\ge0$ be rates. With counting masses the energies are
\[
 \D_w(g)=\tfrac12\sum_{i,j}w_{ij}(g_i-g_j)^2,\qquad
 \D_{w,r}(f)=\tfrac12\sum_{i,j}w_{ij}M_{ij},
\quad M_{ij}=\sum_{A\ni i,\,j\notin A}(f(A)-f(A-i+j))^2.
\]
Here $M_{ij}=M_{ji}$, and diagonal rates have no effect.

\subsection{The star inequality}
Write $T_{ij}A$ for exchange of the bits at $i,j$ and
$\partial_{ij}f(A)=f(A)-f(T_{ij}A)$. This operator is self-adjoint and
$\partial_{ij}^2=2\partial_{ij}$, so
\[
          M_{ij}=\langle f,\partial_{ij}f\rangle
                      =\tfrac12\|\partial_{ij}f\|^2 .
\]

\begin{lemma}[Octopus inequality for exclusion]\label{lem:octopus}
Take nonnegative $a_i$ with $a_x=0$ and $d=\sum_i a_i>0$. Then
\[
                \sum_{i,j} a_i a_j M_{ij}\le2d\sum_i a_i M_{xi}.
\]
\end{lemma}
\begin{proof}
For distinct $i,j,x$ we have
\begin{equation}\label{eq:binary}
 \partial_{ij}g(A)=\partial_{xj}g(T_{ix}A)+\partial_{ix}g(T_{xj}A).
\end{equation}
If the bits at $i,x$ agree, $T_{ix}A=A$ and $T_{ix}T_{xj}A=T_{ij}A$, giving the
identity by cancellation. The case of agreement at $j,x$ is symmetric. Otherwise $i,j$
agree and both terms on the right vanish.

Put $B(i,j,k,l)=\langle\partial_{ij} f,\partial_{kl}f\rangle$. Replacing each
transposition in~\eqref{eq:binary} by identity minus difference gives
\[
 \partial_{ix}\partial_{xj}+\partial_{xj}\partial_{ix}
              =\partial_{ix}+\partial_{xj}-\partial_{ij},
 \qquad 2B(x,i,x,j)=M_{xi}+M_{xj}-M_{ij}.
\]
For distinct $i,j,k,l$ put $P(i,j,k,l)=B(i,j,k,l)$, setting $P=0$ on repetitions.
Disjoint exchanges commute, so on distinct indices $4P=\|\partial_{ij}\partial_{kl}
f\|^2$. In particular $P\ge0$. We claim
\begin{align}\label{eq:replace}
 P(i,j,k,l)\le {}&P(x,j,k,l)+P(i,x,k,l)\notag\\
                 &+P(i,j,x,l)+P(i,j,k,x).
\end{align}
Only distinct indices outside $x$ need proof. Use~\eqref{eq:binary} on the first pair
in $\partial_{ij}\partial_{kl}f$, then on the second pair in a separate copy. Adding
gives twice the mixed difference as a sum of four mixed differences with one index
replaced by $x$, each evaluated at a transposed configuration. Square, use
Cauchy--Schwarz, and sum over configurations. Each transposition permutes the layer,
proving~\eqref{eq:replace}.

To include the overlaps put $U(i,j,k,l)=\one_{\{i=k\}}(M_{ij}+M_{il}-M_{jl})$. Then
\[
 2B(i,j,k,l)=2P(i,j,k,l)+U(i,j,k,l)+U(i,j,l,k)+U(j,i,k,l)+U(j,i,l,k).
\]
A single common endpoint gives the overlap identity above. For equal edges the two
common endpoints each contribute $2M_{ij}$, and a loop gives zero throughout.

For $\sum c_i=0$ let $Q_c$ denote summation over ordered quadruples with weight
$c_ic_jc_kc_l$. Each $U$ term contributes $-(\sum_i c_i^2)\sum_{j,l}c_jc_lM_{jl}$,
since the other terms have a free index. Thus
\[
 0\le\Big\|\sum_{i,j}c_i c_j\partial_{ij}f\Big\|^2
 = Q_c(B)=Q_c(P)-2\Big(\sum_i c_i^2\Big)\sum_{i,j}c_i c_j M_{ij}.
\]
Take $c=a-d\one_{\{x\}}$. In $Q_c(P)$ all terms with two or more replacements by $x$
vanish. The rest sum to the left side of~\eqref{eq:replace} minus its right side,
summed with weights $a_i a_j a_k a_l$, because $d=\sum_i a_i$. Hence $Q_c(P)\le0$ and
$\sum_{i,j}c_i c_j M_{ij}\le0$. Expansion gives the result.
\end{proof}

\subsection{Eliminating a vertex}
We use a linear test for one inequality. The residual after removing all such tests has
mean zero on both layers at every site, which permits induction for the other
inequality.

\begin{lemma}\label{lem:linear}
For $0<r<n$, $\sum_i g_i=0$ and $F(A)=\sum_{i\in A}g_i$, put $b_0=\binom{n-2}{r-1}$. Then
\[
     \sum_A F(A)=0,\quad
     \|F\|^2=b_0\|g\|^2,\quad \D_{w,r}(F)=b_0\D_w(g).
\]
\end{lemma}
\begin{proof}
Each site contributes equally often, and $b_0=\kappa D$ by Lemma~\ref{lem:layers}. For
$i\ne j$, pair sets in the two occupation fibres by exchanging $i$ and $j$. Their
totals differ by $b_0(g_i-g_j)$ since exactly $b_0$ sets move. Thus the fibre totals
are $b_0g_i$ up to a common constant. Pair them with $g_i$ for the norm identity. The
same moving differences give the energy identity for any real rates.
\end{proof}

\begin{lemma}\label{lem:reduce}
Delete $x$ and take $a_i=w_{xi}$ for $i\ne x$, $a_x=0$ and $d=\sum a_i$. On the remaining sites put
\[
                      w'_{ij}=w_{ij}+a_ia_j/d,
\]
omitting the added term for $d=0$. Every nonnegative walk constant for $w$ remains
admissible for $w'$. For $r=k+1$ and the restrictions $f_0(A)=f(A)$, $f_1(B)=f(B+x)$ to
the $r$- and $k$-sets of the remaining sites,
\[
        \D_{w',r}(f_0)+\D_{w',k}(f_1)\le\D_{w,r}(f).
\]
\end{lemma}
\begin{proof}
Extend a walk test $g$ by $g_x=\sum_i a_i g_i/d$, taking zero if $d=0$. When $d>0$,
\[
     \sum_i a_i(g_i-g_x)^2=\frac1{2d}\sum_{i,j}a_i a_j(g_i-g_j)^2 .
\]
Thus the extended energy equals the reduced energy, and the extra vertex only increases
the counting cost at each fixed centre.

For $i,j$ distinct from $x$, $M_{ij}$ splits as the sum for the two restrictions. The
extra energy of the reduced rates is $(2d)^{-1}\sum_{i,j}a_i a_j M_{ij}$, bounded by
the discarded energy $\sum_i a_iM_{xi}$ by Lemma~\ref{lem:octopus}. In the isolated
case both energies in this comparison vanish.
\end{proof}

\begin{theorem}[Caputo, Liggett and Richthammer]\label{thm:unit}
For symmetric nonnegative rates and $1\le r<n$, counting admissibility is equivalent on
the walk and on exclusion, for every real constant.
\end{theorem}
\begin{proof}
It suffices to consider a positive constant $\alpha$. Applying the exclusion inequality
to Lemma~\ref{lem:linear} and cancelling $b_0>0$ gives the walk inequality.

For the converse use induction on $n$. A layer of size at most one has zero variance.
On a nontrivial layer take a centred $f$ and $c_i=D^{-1}\sum_{A\ni i}f(A)$. Write
$F(A)=\kappa^{-1}\sum_{i\in A}c_i$ and $R=f-F$. We have $\sum c_i=0$. Since $b_0=\kappa
D$ by Lemma~\ref{lem:layers}, the fibre totals of $F$ are $Dc_i$, with any common
constant zero by centring. Thus $R$ has zero fibre totals and zero sum. The functions
$F,R$ are orthogonal. Along each fixed pair $i,j$ the changes of $F$ are constant on
the moving sets, and those of $R$ sum to zero. Hence their energies add.

The walk bound on $c$ controls $F$ by the linear identities. At any site $x$ both
restrictions of $R$ have zero sum. Lemma~\ref{lem:reduce} preserves $\alpha$ for the
reduced walk. By induction the reduced exclusion energies bound $\alpha$ times the
respective squared norms. Adding and using the reduction inequality gives
$\alpha\|R\|^2\le\D_{w,r}(R)$, as required.
\end{proof}

\section{The discrete transition operators}\label{ap:gap}
Write $P$ for the walk and $P_r$ for the exclusion step. Explicitly,
\begin{align*}
 Pg(i)&=\frac1{d_i}\sum_{j\sim i}g(j),\\
 P_rf(A)&=\frac1{D_A}\sum_{i\in A}\left(
       \sum_{\substack{j\sim i\\j\in A}}f(A)+
       \sum_{\substack{j\sim i\\j\notin A}}f(A-i+j)\right).
\end{align*}
Here the term with $j\in A$ counts rejected proposals. The gap uses the largest
eigenvalue on the subspace orthogonal to constants in the indicated masses.

\begin{theorem}\label{thm:chains}
For connected $G$ and $1\le r<n$, the displayed operators are reversible for masses
$d,D$, respectively. Their gaps $\gamma,\gamma_r$ are positive. A real constant is
admissible for either energy and its mass cost exactly when it is at most the
corresponding gap.
\end{theorem}
\begin{proof}
The masses are positive. Both averages preserve nonnegativity and constants, and
reversing each legal move gives detailed balance. Hence the operators are self-adjoint.
Pairing each move with its reverse gives
\[
   \langle g,(1-P)g\rangle_d=\En(g),\qquad
   \langle f,(1-P_r)f\rangle_D=\En_r(f).
\]
On either space subtract the weighted mean and minimize the energy on the weighted unit
sphere perpendicular to constants. The sphere is nonempty since each chain has at least
two states. By the spectral theorem the minimum is one minus the largest eigenvalue on
that subspace. This minimum is precisely the largest admissible constant since the
weighted mean minimizes the cost and leaves the energy unchanged on subtraction.
Nonpositive constants are always admissible. For the walk the minimum is positive by
connectivity. Theorem~\ref{thm:mean} then gives positivity for exclusion.
\end{proof}

\begin{corollary}\label{cor:spectral-failure}
For each $c>0$ and every sufficiently large $m$ the operator gaps on $G_{m,1}$ satisfy
$r\gamma_r<c\gamma$ simultaneously for $2\le r\le m$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:graph-failure} and Theorem~\ref{thm:chains} we have $r\gamma_r<c/3\le c\gamma$.
\end{proof}

\begin{corollary}\label{cor:spectral-factor}
For $1\le r<n$, the transfer from every positive admissible walk constant $\alpha$ to
$c\alpha/r$ on every graph of order $n$ and minimum degree at least $s$ in our class
holds exactly when $c\gamma\le r\gamma_r$ on all those graphs.
\end{corollary}
\begin{proof}
Take $\alpha=\gamma$ by Theorem~\ref{thm:chains}. Conversely, for $c\ge0$ substitute
$\alpha\le\gamma$ in the inequality. For $c<0$ admissibility is automatic.
\end{proof}


\begin{thebibliography}{99}
\bibitem{CLR}
P.~Caputo, T.~M. Liggett, and T.~Richthammer,
\emph{Proof of Aldous' spectral gap conjecture},
J. Amer. Math. Soc. \textbf{23} (2010), 831--851.
\doi{10.1090/S0894-0347-10-00659-4}.

\bibitem{Cesi}
F.~Cesi,
\emph{A few remarks on the octopus inequality and Aldous' spectral gap conjecture},
Comm. Algebra \textbf{44} (2016), 279--302.
\doi{10.1080/00927872.2014.975349}. See also \arx{1310.6156v2}.

\bibitem{DS}
P.~Diaconis and L.~Saloff-Coste,
\emph{Comparison theorems for reversible Markov chains},
Ann. Appl. Probab. \textbf{3} (1993), 696--730.
\doi{10.1214/aoap/1177005359}.

\bibitem{DS96}
P.~Diaconis and L.~Saloff-Coste,
\emph{Logarithmic Sobolev inequalities for finite Markov chains},
Ann. Appl. Probab. \textbf{6} (1996), 695--750.
\doi{10.1214/aoap/1034968224}.

\bibitem{HKS}
J.~Hermon, G.~Kozma, and J.~Salez,
\emph{Universality of cutoff for the exclusion process}, preprint (2026),
\arx{2609.31187v2}.

\bibitem{lean}
T.-A. Vu-Le, \emph{Pendant}, Lean~4 formalization of the sharp comparison for discrete
exclusion (2027).
\par{\raggedright\url{https://github.com/vltanh/network-science-open-questions/tree/6091c0a3ad7cdf60fe2fe8ed96a40cb15b922459/answers/packages/diaconis1993.6-pendant/lean}.\par}
\end{thebibliography}
\end{document}